\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A conditional higher abc bound without exceptional nondegenerate tuples},
 pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\numberwithin{equation}{section}
\begin{document}
\title[A conditional higher abc bound]{A conditional higher \(abc\) bound without exceptional nondegenerate tuples}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{}
\begin{abstract}
Assume the truncated Vojta inequality for rational points. For every
primitive \(n\)-tuple of nonzero integers with sum zero and no nonempty
proper vanishing subsum, we bound the maximum absolute value of its entries
by a constant times the radical of their product raised to the power
\(\binom{n-1}{2}+\epsilon\), for every \(\epsilon>0\).
This implies Browkin's strong \(n\)-conjecture and gives the sharp
four-term limsup \(3\) conjectured by Browkin and Brzezi\'nski.
The geometric argument uses all constant linear relations among the
coordinate sections on each exceptional subvariety to construct a
logarithmic determinant. For five and six terms, the limsup of the ratio
of the logarithmic height to the logarithmic radical is rational and
equals the corresponding limsup on a single curve.
\end{abstract}
\maketitle

\section{Two different coprimality conditions}
Write $\operatorname{rad}(m)=\prod_{p\mid m}p$ for $m\ne0$. For a tuple $a$ of $n\ge3$ nonzero integers of sum zero put
\[
 h(a)=\log\max_i|a_i|,\qquad R(a)=\log\operatorname{rad}\Big(\prod_i a_i\Big),
 \qquad B_n=\binom{n-1}{2}.
\]
Call the tuple \emph{primitive} if $\gcd(a_1,\ldots,a_n)=1$ and \emph{nondegenerate} if no nonempty proper subsum vanishes. Write $A(n)$ for primitive nondegenerate tuples and $B(n)$ for pairwise coprime tuples, allowing vanishing subsums in the latter set. Since $R(a)=0$ exactly when $h(a)=0$, we form the quotient only for $h(a)>0$. For either set $\mathcal S$ write $Q_{\mathcal S}$ for the upper limit of $h(a)/R(a)$ as $h(a)\to\infty$ within $\mathcal S$.

Browkin and Brzezi\'nski \cite{bb} predict $Q_{A(n)}=2n-5$. Browkin's strong $n$-conjecture asks for $Q_{B(n)}<\infty$ \cite{browkin,hks}. Under Hypothesis~\ref{hyp:v} we prove
\[
 Q_{A(n)}\le B_n,\qquad Q_{B(n)}\le B_n,\qquad Q_{A(4)}=3.
\]
For $n\ge5$ the difference $B_n-(2n-5)=(n-3)(n-4)/2$ is positive. Our bound does not determine $Q_{A(n)}$ for $n\ge5$.

The geometric results of Section~\ref{sec:geo} are unconditional.
The arithmetic upper bounds depend on Hypothesis~\ref{hyp:v}.

On the hyperplane $H=\{\sum_i x_i=0\}$, the coordinate hyperplanes
cut out a simple normal crossings divisor $D_H$ with
$K_H+D_H\sim\mathcal O_H(1)$. Thus Hypothesis~\ref{hyp:v} gives the
coefficient $1+\epsilon$ off a proper closed subset. Vojta's four-term
example \cite[pp.~7--8]{vojta} shows that the same coefficient cannot hold on all of $H$ for arbitrarily small $\epsilon>0$.
The determinant construction is related to the function field estimates of
Brownawell and Masser \cite{bm}, the rank bound of
\cite[Theorem 2.2]{deb}, and the relative Wronskian of
\cite[Theorem 3.1]{goel}. Henriksson \cite[Lemma 4]{hen} also uses all
constant relations. For subvarieties spanning $H$, we take the exterior
product of the first-order rows in Proposition~\ref{prop:dim} to improve
the bound on the tensor power.

\section{A logarithmic determinant with several relations}\label{sec:geo}

For the geometric argument, let $k$ be an algebraically closed field of
characteristic zero.  Let $Y$ be smooth, integral and projective of
dimension $d>0$ over $k$. Let $s_1,\ldots,s_n$ be nonzero sections
generating a line bundle $L$, and assume that the corresponding morphism to
$\mathbf P^{n-1}$ is generically finite onto its image. Assume also that
\[
  \sum_i s_i=0,\qquad \sum_{i\in I}s_i\ne0
  \quad(\varnothing\ne I\subsetneq\{1,\ldots,n\}).
\]
Here the inequalities mean nonvanishing as sections. The reduced union
$D$ of the zero divisors of the $s_i$ is assumed to have simple normal
crossings. Write $A=\det\Omega^1_Y(\log D)=\mathcal O_Y(K_Y+D)$, and
$r=\dim_k\langle s_1,\ldots,s_n\rangle$.

\begin{lemma}\label{lem:det}
There is an integer $m$ with $1\le m\le\binom r2$ such that
$H^0(Y,A^{\otimes m}\otimes L^{-1})\ne0$.
\end{lemma}

\begin{proof}
Put $F=k(Y)$, $f_i=s_i/s_n$ and
$R=\{c\in k^n:\sum_i c_i f_i=0\}$. Thus $\dim_k R=n-r$ and
$\mathbf1=(1,\ldots,1)\in R$. Since $F$ is finite separable over
$k(f_1,\ldots,f_n)$, the global forms $d\log f_i$ span
$\Omega^1_{F/k}$. Choose a
subset of $d$ such forms which is a basis at the generic point. Its $(d-1)$-fold wedges,
omitting one term at a time, give sections
\[
  V_j\in H^0(Y,\wedge^{d-1}\Omega^1_Y(\log D))
     =H^0(Y,T_Y(-\log D)\otimes A),\qquad 1\le j\le d.
\]
For $d=1$ the empty wedge is $1$.  In a local frame $e$ of $A$ write
$V_j=\delta_j\otimes e$. The $\delta_j$ are regular logarithmic vector
fields and form an $F$-basis of $\operatorname{Der}_k F$ at the generic point.

\smallskip
\noindent\emph{The rank calculation.}
Work first in one frame at the generic point. For a word $w$ in the
$\delta_j$ let $\delta_w$ denote the composition, with the empty word
acting as the identity. Write $W_t\subset F^n$ for the span over $F$ of
\[
   (c_i\delta_w f_i)_{i=1}^n,\qquad c\in R,\quad |w|\le t.
\]
Every row has sum zero. We have $\dim_F W_0=n-r$. If $W_t=W_{t+1}$,
the product rule makes $W_t$ stable under all $\delta_j$. A reduced
row-echelon basis of $W_t$ then has entries in $k$. Indeed, each derivative
of each basis vector lies in $W_t$ and is zero in every pivot column, so
vanishes. The joint constants are $k$ since the derivations span and $k$
is algebraically closed in $F$.

For a constant vector $b\in k^n$ annihilating this stable space, comparison
with the order-zero rows gives
$\operatorname{diag}(b)R\subset R$. Since $\mathbf1\in R$,
$(P(b_i))_i\in R$ for every polynomial $P\in k[T]$. If the coordinates
of $b$ take two or more values, interpolation gives the indicator of one
nonempty proper level set in $R$, contradicting the subsum hypothesis.
Thus only constant multiples of $\mathbf1$ annihilate the stable space
over $k$. Its constant basis implies that its dimension over $F$ is $n-1$.

It follows that the dimension increases at each step until reaching
$n-1$. Extend a basis of rows of $W_0$ to bases of successive $W_t$,
using actual rows at every step. The resulting $n-1$ rows have
$r-1$ positive orders, whose $j$th smallest is at most $j$. Their
sum $m$ lies between $1$ and $\binom r2$, since the image has dimension $d$ and lies in $\mathbf P^{r-1}$, so $r\ge d+1\ge2$.

\smallskip
\noindent\emph{Regularity and gluing.}
Keep the selected words and relation vectors, and in each local frame
form the matrix $M_e$ with the corresponding normalized rows
\[
  \left(c_i\frac{\delta_w f_i}{f_i}\right)_{i=1}^n .
\]
These entries are regular even at the boundary. Indeed, $f_i$ is locally
a unit times a Laurent monomial in boundary parameters, so each
$\delta_j f_i/f_i$ is regular. For $g=\delta_w f_i/f_i$ the next quotient
is $\delta_jg+g\,\delta_j f_i/f_i$, which proves the assertion inductively.

When $e'=u e$, each new vector field is $u^{-1}\delta_j$. The order-$q$
row in the new frame equals $u^{-q}$ times the old row plus an
$F$-linear combination of lower-order rows with the same relation vector,
by the product rule. Applying this formula in both directions to all
candidate rows shows that each filtered row space is independent of the
frame. Normalization multiplies every row on the right by the same
invertible diagonal matrix over $F$. Hence the selected rows of orders
less than $q$ span the lower-order corrections. In increasing order of
length the change of rows is block lower triangular, with diagonal blocks
$u^{-q}I$. Each signed maximal minor therefore transforms by $u^{-m}$. These
identities hold as regular functions on overlaps since they hold at the
generic point. Hence the signed maximal minors define sections
$p_i\in H^0(Y,A^{\otimes m})$.

Over $F$, the matrix has rank $n-1$ and kills $(f_i)_i$. Its signed
cofactor vector is therefore nonzero and proportional to $(f_i)_i$.
Thus $p_i s_j=p_j s_i$ everywhere. On $\{s_i\ne0\}$ the quotient
$p_i/s_i$ is regular, and these quotients agree wherever both are defined.
The open sets cover $Y$, giving the nonzero section required.
\end{proof}

\subsection{A refinement for the full linear span}
\begin{proposition}\label{prop:dim}
If $r=n-1$, the integer $m$ in Lemma~\ref{lem:det} may be taken at most $\binom{n-d}{2}$.
\end{proposition}
\begin{proof}
Here $R=k\mathbf 1$. After normalization the rows of order zero and one are
\[
 \mathbf 1,\qquad (\delta_j f_i/f_i)_{i=1}^n\quad(1\le j\le d).
\]
They are independent. The final coordinate of each derivative row is zero since $f_n=1$, and the logarithmic differentials span the cotangent space at the generic point. Start the adapted basis with these $d+1$ rows. There are $n-2-d$ further rows, with orders $q_j\le j+1$ for $1\le j\le n-2-d$.

Use a local frame $e$ of $A$. Now replace the $d$ first derivative rows by the normalized derivative rows taken along a local basis of the logarithmic tangent bundle whose exterior product is dual to $e$. Such a basis exists locally by rescaling one member by a unit. The resulting minors are regular and generically nonzero as a vector, since the replaced rows span the same space generically. For the higher-order rows continue to use the original words in $V_j/e$. The lower-order row spaces over $F$ are unchanged by the replacement. Under $e'=u e$ the changes among the $d$ first derivative rows have determinant $u^{-1}$, while the higher rows still change by $u^{-q_j}$ modulo the preceding rows. Hence the minors now give sections of $A^{\otimes m}$ with
\[
 m=1+\sum_j q_j\ \le\ 1+\sum_{j=1}^{n-2-d}(j+1)=\binom{n-d}{2}.
\]
The common kernel and the gluing of cofactor quotients are unchanged.
\end{proof}

For $d=n-2$ we obtain $m=1$. If $n\ge4$ and either $d\ge2$ or
$r\le n-2$, we may take $m\le\binom{n-2}{2}$, by the proposition
when $r=n-1$ and by Lemma~\ref{lem:det} otherwise.

\section{Removing the exceptional loci}

We use the absolute logarithmic Weil height and its usual functoriality \cite{hs}.

\begin{hypothesis}\label{hyp:v}
Let $Y$ be a smooth geometrically integral projective variety over
$\mathbf Q$, $D$ a reduced simple normal crossings divisor on $Y$, and
$L$ a big line bundle on $Y$. For every rational $\eta>0$ there are
a proper closed $\mathbf Q$-subset $Z\subsetneq Y$ containing
$\operatorname{Supp}D$ and a constant $C$ such that
\[
 h_{K_Y+D}(y)\le N^{(1)}(D,y)+\eta h_L(y)+C
 \qquad\text{for all }y\in(Y\setminus Z)(\mathbf Q).
\]
Here $N^{(1)}(D,y)$ is the sum of $\log p$ over primes outside a
fixed finite set at which $y$ reduces into the closure of $D$ on a
fixed proper model. Each prime is counted once.
\end{hypothesis}
This is the rational-point case of the truncated Vojta inequality
in \cite[Theorem A]{oai}. Taking $K=F=\mathbf Q$ and degree bound
one makes the logarithmic discriminant term vanish.

\begin{theorem}\label{thm:height}
Under this hypothesis, fix $n\ge3$ and $\epsilon>0$, and put
$B_n=\binom{n-1}2$. All primitive integer tuples $a$ with nonzero entries
summing to zero and no proper nonempty zero subsum satisfy
\[
  \log\max_i |a_i|
     \le (B_n+\epsilon)\log\operatorname{rad}\left(\prod_i|a_i|\right)
          +O_{n,\epsilon}(1).
\]
\end{theorem}

\begin{proof}
Let $H\subset\mathbf P^{n-1}$ be the sum-zero hyperplane, and let $U$
be the open locus in $H$ where no proper nonempty subsum vanishes.
Prove the bound on $U(\mathbf Q)\cap X$ for closed
$\mathbf Q$-subvarieties $X\subset H$ by induction on their dimension,
allowing the constant to depend on $X$. For zero-dimensional $X$ the set of rational points is finite.
Pass to irreducible components and discard any disjoint from $U$.
If the rational points in question fail to be dense, apply induction to their Zariski closure.
If $X$ is integral with dense rational points, its smooth locus
contains a rational point. This point lies on a unique geometric
component, which is therefore Galois invariant. Since the geometric
components are conjugate and $X$ is geometrically reduced in
characteristic zero, $X$ is geometrically integral.

Choose a projective resolution $\pi:Y\to X$ with
$D=(\pi^{-1}\{\prod_i x_i=0\})_{\rm red}$ simple normal crossings.
Resolve $X$ first and then take an embedded resolution of the
pullback of the coordinate boundary. Only components lying over that
boundary enter $D$. The bundle $L=\pi^*\mathcal O_X(1)$ is
big since $\pi$ is birational, and the pulled-back coordinate sections satisfy the lemma after
base change to $\overline{\mathbf Q}$. Global sections commute with
field extension, so $m(K_Y+D)-L$ has a nonzero section over $\mathbf Q$
for some $m\le B_n$. Off its zero divisor the associated height is
bounded below, giving $h_L\le m h_{K_Y+D}+O(1)$.

Fix rational $0<\eta<1/B_n$ so small that
$B_n/(1-B_n\eta)\le B_n+\epsilon$. For a rational point $y$ off the two
exceptional sets, the hypothesis gives
\[
    (1-m\eta)h_L(y)\le mN^{(1)}(D,y)+O(1).
\]
After inverting finitely many primes, the proper models and the
morphism to projective space extend over the base, and the support
of the closure of $D$ is the inverse image of the coordinate boundary.
Indeed, the two defining ideals have the same radical on the generic
fibre, so each ideal contains a power of the other. These inclusions
extend after clearing denominators on a finite affine cover.
Let $a$ be a primitive representative of $\pi(y)$. Its coordinates
do not all vanish modulo any prime. By properness and compatibility
of reduction with $\pi$, at each good prime $p$ the reduction of $y$
lies on the boundary if and only if $p\mid\prod_i a_i$.
Thus $N^{(1)}(D,y)=R(a)+O(1)$.
Also $h_L(y)=\log\max_i|a_i|+O(1)$. The ratio $m/(1-m\eta)$ is
increasing on the relevant interval, so the desired estimate follows.
Over the isomorphism locus of $\pi$ every rational point lifts to a
rational point. Its complement is a proper closed subset of $X$.
The two exceptional sets on $Y$ have closed images by properness,
of dimension at most $\dim Y-1=\dim X-1$. Apply induction to the
union of these images and the complement of the isomorphism locus.
There are only finitely many components at each step and the
dimension strictly decreases. Starting with $X=H$ gives a constant
depending only on $n$ and $\epsilon$.
For any fixed $\epsilon>0$ the bound implies that $R(a)\to\infty$
as $h(a)\to\infty$. Dividing by $R(a)$, taking the limsup and then
letting $\epsilon\downarrow0$ gives $Q_{A(n)}\le B_n$.
\end{proof}

\begin{corollary}\label{cor:strong}
Under the same hypothesis, Browkin's strong $n$-conjecture holds with
$Q_{B(n)}\le B_n$.
\end{corollary}

\begin{proof}
For a pairwise coprime tuple of nonzero integers summing to zero, split
the indices into minimal zero-sum blocks. Choose a block containing
an entry of largest absolute value. Every block is primitive. If the
chosen block has size two, both its entries have absolute value one.
Otherwise apply the theorem to the chosen block, whose radical and
coefficient are bounded by those of the full tuple. The resulting
estimate also shows that bounded radicals allow only finitely many
tuples. Hence along distinct tuples with radical greater than one we
may divide by the logarithm of the radical, take the upper limit,
and let $\epsilon$ tend to zero.
\end{proof}

\subsection{The bound away from curves spanning the hyperplane}
\begin{corollary}\label{cor:curves}
Assume Hypothesis~\ref{hyp:v}. For $n\ge4$ and $\epsilon>0$ there is a finite collection of geometrically integral curves over $\mathbf Q$ spanning $H$ such that
\[
 h(a)\le \left(\binom{n-2}{2}+\epsilon\right)R(a)+O_{n,\epsilon}(1)
\]
for every $a\in A(n)$ whose projective point lies off those curves.
\end{corollary}
\begin{proof}
Repeat the proof of Theorem~\ref{thm:height} with target coefficient
$\binom{n-2}{2}+\epsilon$, choosing $\eta$ accordingly. At each step
first pass to the Zariski closure of the rational points in $U$
and its irreducible components with dense rational points.
Retain each curve spanning $H$ and stop the induction on that component.
On every other positive-dimensional component the bound following
Proposition~\ref{prop:dim} applies. The induction has finite depth
and finitely many components at each step. The zero-dimensional
components contribute only finitely many points.
\end{proof}

\section{The sharp four-term case}
Let $t=2^j$ for $j\ge1$ and $c=1+t$. The classical cubic identity used in \cite[Remark 5(2)]{hks} gives
\[
 a=(1,t^3,-c^3,3tc)\in A(4).
\]
Indeed there is one negative entry, of absolute value equal to the sum of all three positive entries. A proper vanishing subsum is impossible. The first entry proves primitivity. Since $3tc<c^3$,
\[
 h(a)=3\log c,\qquad
 R(a)=\log\operatorname{rad}(6c)\le \log c+\log 6 .
\]
This proves $Q_{A(4)}\ge3$ unconditionally. Theorem~\ref{thm:height} with $B_4=3$ gives $Q_{A(4)}=3$ under Hypothesis~\ref{hyp:v}. These tuples are not pairwise coprime.

To see that Lemma~\ref{lem:det} is sharp, homogenize the four entries.
\[
 [u:v]\longmapsto[u^3:v^3:-(u+v)^3:3uv(u+v)].
\]
The sections generate $\mathcal O_{\mathbf P^1}(3)$ and have rank three. The reduced boundary consists of the zeros of $uv(u+v)$, so $\deg(K_{\mathbf P^1}+D)=1$. A nonzero section of $m(K_{\mathbf P^1}+D)-L$ requires $m\ge3$.

\section{The five- and six-term exponents are attained on curves}
For $n=5,6$, the coefficients $\binom{n-2}{2}$ in
Corollary~\ref{cor:curves} are respectively $3$ and $6$, strictly
below the lower bounds $5$ and $7$ of \cite[Theorem 1]{bb}.

Let $C\subset H$ be a geometrically integral projective curve over $\mathbf Q$ meeting $U$. Let $Y$ be its normalization, $L$ the pullback of $\mathcal O(1)$ and $D$ the reduced inverse image of the coordinate boundary. Put
\[
 \ell=\deg L,\qquad s=\deg D,\qquad g=g(Y),\qquad
 \lambda(C)=\frac{\ell}{2g-2+s}.
\]
Here $s$ counts geometric points. The denominator is positive by Lemma~\ref{lem:det}, since $\ell>0$. Suppose $C(\mathbf Q)$ is infinite. Define $Q(C)$ as the upper limit of $h(a)/R(a)$ along primitive representatives of $U(\mathbf Q)\cap C$ of unbounded height. Since $C$ meets $U$, both $C\setminus U$ and the singular locus of $C$ are finite. We may thus compute $Q(C)$ on the normalization after deleting finitely many points.

\begin{lemma}\label{lem:slope}
For every such curve with infinitely many rational points,
$Q(C)\ge\lambda(C)$ unconditionally. Under Hypothesis~\ref{hyp:v} equality holds.
\end{lemma}
\begin{proof}
The normalization has infinitely many rational points. By Faltings' theorem \cite{falt}, $g$ is zero or one. On a smooth projective curve, for any divisor $M$ we have
\[
 \lim_{h_L(P)\to\infty}\frac{h_M(P)}{h_L(P)}
       =\frac{\deg M}{\ell}.
\]
For rationals $a<\deg M/\ell<b$, both $M-aL$ and $bL-M$ are ample
after clearing denominators. Their heights are bounded below, so
$a h_L-O(1)\le h_M\le b h_L+O(1)$, proving the limit.
Put $\delta=(2g-2+s)/\ell>0$. For each rational $0<\eta<\delta$,
Hypothesis~\ref{hyp:v} excludes only finitely many points.
Using $N^{(1)}(D,P)=R(a)+O(1)$ as in Theorem~\ref{thm:height}
and $h_L(P)=h(a)+O(1)$, we obtain
\[
 \liminf_{h(a)\to\infty}\frac{R(a)}{h(a)}\ge\delta-\eta>0
 \qquad\text{on } C.
\]
Taking reciprocals and letting $\eta\downarrow0$ gives
$Q(C)\le\lambda(C)$.

For genus one the reverse inequality follows from $R(a)\le h_D(P)+O(1)$ and the same comparison for $M=D$. Indeed the full finite local heights count each contact with multiplicity, while the remaining local heights for an effective divisor are bounded below. Thus $\limsup R(a)/h(a)\le s/\ell$, giving $Q(C)\ge\ell/s$. For genus zero, identify $Y$ with $\mathbf P^1$ using a rational point. Choose a squarefree binary form $G\in\mathbf Z[X,Y]$ of degree $s$ cutting out $D$. For primitive coordinates $[x:y]$ off $D$ and $B=\max(|x|,|y|)$ we have
\[
 h(a)=\ell\log B+O(1),\qquad
 R(a)=\log\operatorname{rad}(G(x,y))+O(1).
\]
We construct points with $B\to\infty$ and $\log\operatorname{rad}(G(x,y))\le(s-2)\log B+O(1)$.

If the boundary points are all rational, send two to $0$ and $\infty$. The new form is $XY$ times a form of degree $s-2$. Take $[x:y]=[p^j:1]$ for a fixed prime $p$. After discarding finitely many $j$, the points map into $U$ and avoid the exceptional points of the normalization. The factor $XY$ adds at most $\log p$ to the logarithmic radical. The remaining factor has absolute value $O(B^{s-2})$.

Otherwise choose a nonrational boundary point, with irreducible polynomial of degree at least two. At a prime $p$ splitting completely in its splitting field and avoiding the discriminant and leading coefficient, it has a root $\alpha\in\mathbf Z_p\setminus\mathbf Q$. Such primes exist by Chebotarev. Fix this $p$. Division by the monic polynomial $X-\alpha Y$ in $\mathbf Z_p[Y][X]$ gives zero remainder since $G(\alpha,1)=0$. For each $m\ge1$ reduce $u-\alpha v$ modulo $p^m$ on the grid $0\le u,v\le\lceil p^{m/2}\rceil$. Two distinct pairs have the same residue. Their difference $(x_0,y_0)$ satisfies
\[
 v_p(x_0-\alpha y_0)\ge m,\qquad
 0<\max(|x_0|,|y_0|)\le 2p^{m/2}.
\]
Divide by $b=\gcd(x_0,y_0)>0$ and write $t=v_p(b)$. Then
\[
 v_p(x-\alpha y)\ge m-t,\qquad
 2\log B\le (m-2t)\log p+2\log 2 .
\]
Since $p^t\le b\le 2p^{m/2}$, we have $m-t\to\infty$.
If $B$ were bounded along a subsequence, some fixed nonzero pair
$(x,y)$ would recur infinitely often, forcing $x=\alpha y$,
contrary to $\alpha\notin\mathbf Q$. Hence $B\to\infty$.
We may discard the finitely many forbidden points, in particular
those with $G(x,y)=0$. Now $v_p(G(x,y))\ge m-t$, whereas the
radical counts $p$ only once. Since $|G(x,y)|\ll_G B^s$, we get
\[
 \log\operatorname{rad}(G(x,y))
 \le s\log B-(m-t-1)\log p+O(1)
 \le (s-2)\log B+O(1).
\]
Indeed, $2\log B-(m-t-1)\log p\le (1-t)\log p+2\log 2$,
which is bounded above independently of $m$. As $s\ge3$, this
sequence gives $Q(C)\ge\ell/(s-2)$.
\end{proof}

\begin{theorem}\label{thm:max}
Assume Hypothesis~\ref{hyp:v}. For $n=5,6$ the value $Q_{A(n)}$ is rational. More precisely, there is a finite nonempty collection $\mathcal C$ of curves as above, spanning $H$ and having infinitely many rational points, for which
\[
 Q_{A(n)}=\max_{C\in\mathcal C}\frac{\deg C}{2g(Y_C)-2+\deg D_C}.
\]
\end{theorem}
\begin{proof}
Fix $\epsilon=1/2$ in Corollary~\ref{cor:curves}. Choose a sequence
in $A(n)$ with heights tending to infinity and quotients tending to
$Q_{A(n)}$. By \cite[Theorem 1]{bb}, $Q_{A(n)}\ge 2n-5$.
An infinite subsequence outside the resulting curves would have
limsup at most $7/2$ for $n=5$ and $13/2$ for $n=6$, respectively,
contradicting this lower bound. Some curve therefore contains an
infinite subsequence. Retain all curves meeting $U$ with infinitely
many rational points. Each satisfies $Q(C)\le Q_{A(n)}$, and the
curve containing the subsequence gives equality. Apply
Lemma~\ref{lem:slope}, noting that $\ell=\deg C$ since the
normalization is birational.
\end{proof}

Under Hypothesis~\ref{hyp:v} we thus have
$5\le Q_{A(5)}\le6$ and $7\le Q_{A(6)}\le10$.
Theorem~\ref{thm:max} reduces the exact values to the degrees,
genera and reduced boundary degrees of the curves in $\mathcal C$.

\section{A consequence for sums of perfect powers}
\begin{corollary}
Assume Hypothesis~\ref{hyp:v}. Fix $n\ge3$ and integers $e_i\ge2$ with $\sigma=\sum_i e_i^{-1}<1/B_n$. There are only finitely many tuples of positive integers $x_i$ and signs $\varepsilon_i\in\{-1,1\}$ for which
\[
 \sum_{i=1}^n\varepsilon_i x_i^{e_i}=0,\qquad
 \gcd(x_1,\ldots,x_n)=1,
\]
and no nonempty proper subsum vanishes. With pairwise coprimality one can drop the subsum restriction.
\end{corollary}
\begin{proof}
Put $a_i=\varepsilon_i x_i^{e_i}$. Each $a_i$ has the same prime divisors as $x_i$, so the relevant coprimality condition is preserved. Then $R(a)\le\sum_i\log x_i\le\sigma h(a)$. Choose $\epsilon>0$ with $(B_n+\epsilon)\sigma<1$. Theorem~\ref{thm:height} or the pointwise bound in the proof of Corollary~\ref{cor:strong} gives $(1-(B_n+\epsilon)\sigma)h(a)\le O_{n,\epsilon}(1)$. A bounded height bounds each base, and there are finitely many choices of signs.
\end{proof}

\section*{Use of artificial intelligence}
GPT-6.3 Astra provided the proof presented in this paper. The authors
revised and formalized the proof.

\end{document}